\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Two conjectures of Brandts and Cihangir on the dihedral angles of simplices},pdfauthor={August Norman}}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\conv}{conv}\DeclareMathOperator{\inter}{int}\DeclareMathOperator{\spn}{span}
\title{Two conjectures of Brandts and Cihangir\\ on the dihedral angles of simplices}
\author{August Norman}\date{2 January 2027}
\begin{document}\maketitle\emergencystretch=3em
\begin{abstract}
We settle two conjectures of Brandts and Cihangir. The first is true: if all $k$-dimensional faces of an $n$-simplex are nonobtuse, then each facet makes an obtuse dihedral angle with at most $n-k$ other facets. The second is false in every dimension $n\ge5$: there is an $n$-simplex whose facets are all sub-orthocentric but which is not sub-orthocentric, and which even has an obtuse dihedral angle. The proofs were generated by an AI model, and both theorems have been checked in the Lean proof assistant.
\end{abstract}

\section{Introduction}
Let $S$ be an $n$-simplex with vertices $v_0,\dots,v_n$, and let $F_i$ be the facet opposite $v_i$. A simplex is \emph{nonobtuse} if none of its dihedral angles, between two facets, is obtuse. By a \emph{$k$-face} we mean a $k$-dimensional face. Brandts and Cihangir \cite{BC} study simplices whose $k$-faces are all nonobtuse. They made two conjectures.

\begin{theorem}[Conjecture 3.25 of \cite{BC}]\label{A}
Let $1\le k\le n$ and let $S$ be an $n$-simplex whose $k$-faces are all nonobtuse. Then each facet of $S$ makes an obtuse dihedral angle with at most $n-k$ other facets. So $S$ has at most $\lfloor\frac12(n+1)(n-k)\rfloor$ obtuse dihedral angles.

In matrix form, let $G$ be the Gram matrix of the vectors $v_i-v_\ell$ $(i\ne\ell)$ for some vertex $v_\ell$, let $Gx=(1,\dots,1)^\top$ and let $Gy_j=e_j$. Then $x$ has at most $n-k$ negative entries, and $y_j$ has at most $n-k+1$ positive entries.
\end{theorem}
\noindent For $k=1$ this is a theorem of Fiedler \cite{Fie}, and for $k=n$ it is trivial. Brandts and Cihangir proved it for $k=2$ and $k=n-1$.

\medskip\noindent\textbf{Wording.} We read two small details of the printed conjecture differently, in line with the rest of \cite{BC}. The last bound is printed there as $k+1$. We believe that $n-k+1$ is meant, since it agrees with the case $k=n-1$ proved in \cite[Theorem 3.11]{BC}; see also Remark \ref{sharp}. The first claim is printed for the normals of $S$. We state it for the facets, as in \cite[Theorems 3.10 and 3.24]{BC}. Neither point affects the substance of the conjecture.

\medskip The second conjecture concerns a smaller class of simplices. Let $T$ be a nonobtuse simplex with vertices $t_a$ and opposite facets $T_a$. Then each $t_j$ projects orthogonally onto a point $\pi_j$ of $T_j$. For each $\ell$ put
\[T^{(\ell)}=\bigcap_{j\ne\ell}\conv(\{\pi_j\}\cup T_\ell).\]
The \emph{sub-orthocentric set} $T_*$ is obtained from $T$ by removing $\inter T^{(\ell)}$ and the relative interior of $T_\ell$, for every $\ell$ for which $T^{(\ell)}$ has nonempty interior \cite[Definition 7.3]{BC}. A simplex is \emph{sub-orthocentric} if its facets are nonobtuse and each vertex projects into the sub-orthocentric set of the opposite facet \cite[Definition 7.4]{BC}. Such a simplex is nonobtuse. Conjecture 7.5 of \cite{BC} says that a simplex with only sub-orthocentric facets is sub-orthocentric. It is proved there in dimension $4$.

\begin{theorem}\label{B}
For every $n\ge5$ there is an $n$-simplex in $\R^n$ whose facets are all sub-orthocentric, but which has an obtuse dihedral angle, and so is not sub-orthocentric.
\end{theorem}
\noindent So Conjecture 7.5 is false in every dimension $n\ge5$. The conclusion of \cite[Theorem 7.6]{BC}, which is stated there under the assumption of that conjecture, also fails, with $k=n-1$. We know of no earlier answer to either conjecture.

\section{Normals, weights and faces}
Let $q_i$ be the gradient, in the direction space of $S$, of the $i$-th barycentric coordinate. It is an inward normal of $F_i$, and
\begin{equation}\label{dual}
\ip{q_i}{v_a-v_b}=\delta_{ia}-\delta_{ib},\qquad \sum_iq_i=0 .
\end{equation}
The dihedral angle between $F_i$ and $F_j$ is $\pi$ minus the angle between $q_i$ and $q_j$, so it is obtuse if and only if $\ip{q_i}{q_j}>0$. For $i\ne j$ we call $w_{ij}=-\ip{q_i}{q_j}$ the \emph{weight} of the pair $\{i,j\}$, and we put $w_i=\ip{q_i}{q_i}=\sum_{j\ne i}w_{ij}>0$. So $S$ is nonobtuse if and only if all weights are nonnegative. This dictionary between simplices and weighted graphs is due to Fiedler \cite{FieB}.

By \eqref{dual}, every vector $z$ in the direction space of $S$ satisfies, for each fixed $r$,
\begin{equation}\label{exp}
z=\sum_{i\neq r}\ip z{v_i-v_r}\,q_i .
\end{equation}

\noindent\textbf{Projections.} The projection of $v_i$ on $F_i$ is $v_i-q_i/w_i$. Its barycentric coordinates are $w_{ia}/w_i$ at $v_a$, for $a\ne i$.

\medskip\noindent\textbf{Faces.} Let $T$ be a face of $S$ and let $q^T_a$ be its normals. Then $q^T_a$ is the orthogonal projection of $q_a$ on the direction space of $T$, and $q_e$ is orthogonal to that space if $v_e\notin T$. If $T=F_k$, then $q^T_a=q_a-\frac{\ip{q_a}{q_k}}{w_k}q_k$, so the weights of $F_k$ are
\begin{equation}\label{elim}
w^k_{ij}=w_{ij}+\frac{w_{ik}w_{jk}}{w_k}\qquad(i,j\ne k).
\end{equation}

\noindent\textbf{Existence.} Let $w_{ij}=w_{ji}$ be real numbers such that
\begin{equation}\label{energy}
\sum_{i<j}w_{ij}(X_i-X_j)^2>0\qquad\text{for every nonconstant }X\in\R^{n+1}.
\end{equation}
Then they are the weights of an $n$-simplex. Indeed, restricting to $X_0=0$ gives a positive definite form on $\R^n$ with matrix $L$, where $L_{ij}=-w_{ij}$ for $i\ne j$ and $L_{ii}=\sum_{j\ne i}w_{ij}$. Let $q_1,\dots,q_n\in\R^n$ have Gram matrix $L$, let $v_1,\dots,v_n$ be the dual basis and let $v_0=0$. The simplex with these vertices has normals $q_1,\dots,q_n$ and $q_0=-\sum_{i\geq1}q_i$, hence the given weights.

\section{Proof of Theorem \ref{A}}
Suppose that a facet, say $F_0$, makes obtuse angles with at least $n-k+1$ others. Choose a set $J$ of exactly $n-k+1$ such indices, so $\ip{q_0}{q_j}>0$ for $j\in J$. Let
\[p=\sum_{j\in J}y_jq_j\]
be the orthogonal projection of $q_0$ on $\spn\{q_j:j\in J\}$. We show that $y_j\le0$ for each $j\in J$.

Let $T$ be the face whose vertices are all $v_i$ with $i\notin J\setminus\{j\}$. It has $k+1$ vertices, including $v_0$ and $v_j$, so it is a nonobtuse $k$-face. Apply \eqref{exp} to $z=q^T_j$ with $r=0$. By \eqref{dual} for $T$, the coefficient of $q_i$ is $0$ for every $v_i\in T$ with $i\ne0,j$. So $q^T_j\in\spn\{q_i:i\in J\}$, and therefore
\[\ip p{q^T_j}=\ip{q_0}{q^T_j}=\ip{q^T_0}{q^T_j}\le0 .\]
On the other hand, $q_e$ is orthogonal to $q^T_j$ for each $e\in J\setminus\{j\}$, so $\ip p{q^T_j}=y_j\ip{q_j}{q^T_j}=y_j|q^T_j|^2$. Hence $y_j\le0$.

It follows that $|p|^2=\ip{q_0}p=\sum_{j\in J}y_j\ip{q_0}{q_j}\le0$, so $p=0$. Then $q_0$ is orthogonal to every $q_j$ with $j\in J$, a contradiction. This proves the bound for each facet. Summing over the $n+1$ facets counts every obtuse angle twice, which gives the second bound.

For the matrix form, let $x_i$ $(i\ne\ell)$ be the entries of $x$. The vector $z=\sum_ix_i(v_i-v_\ell)$ has inner product $1$ with each $v_i-v_\ell$, so $z=-q_\ell$ by \eqref{dual}. Hence $x_i=\ip{q_i}z=-\ip{q_i}{q_\ell}$, which is negative exactly when $F_i$ and $F_\ell$ make an obtuse angle. In the same way the $i$-th entry of $y_j$ is $\ip{q_i}{q_j}$. It is positive for $i=j$, and otherwise exactly when $F_i$ and $F_j$ make an obtuse angle.\qed

\begin{remark}[not checked in Lean]\label{sharp}
(a) \emph{The bound $n-k$ is attained for all $1\le k\le n$.} Let $J\subset\{1,\dots,n\}$ have $n-k$ elements. Put $w_{0j}=-\varepsilon$ for $j\in J$, and give all other pairs weight $1$. For small $\varepsilon>0$ this satisfies \eqref{energy}, and $F_0$ makes obtuse angles with exactly $n-k$ facets. All $k$-faces are nonobtuse. To see this, let $\varepsilon\to0$. A $k$-face $T$ containing $v_0$ and some $v_j$ with $j\in J$ has at most $k-1$ other vertices, so it misses one of the $k$ vertices $v_r$ with $r\notin J\cup\{0\}$. By \eqref{elim}, eliminating $v_r$ makes the weight of $\{0,j\}$ positive at $\varepsilon=0$, and eliminating further vertices does not decrease it. So in the $k$-faces all weights are positive at $\varepsilon=0$, and hence for small $\varepsilon$.

(b) \emph{The bound $k+1$.} In this example take $\ell\notin J\cup\{0\}$. Then the solution of $Gy=e_0$ has exactly $n-k+1$ positive entries, which is more than $k+1$ when $2k<n$. When $2k\ge n$ the bound $k+1$ is true, but not stronger than $n-k+1$. This is why we read the printed bound as a misprint.
\end{remark}

\section{A criterion}
\begin{lemma}\label{crit}
Let $S$ be a simplex of dimension at least $3$ with nonnegative weights. Suppose that for all $v\ne\ell$ there are distinct $i,j\notin\{v,\ell\}$ with
\begin{equation}\label{good}
w_{vi}\,w_{\ell j}\le w_{v\ell}\,w_{ij}.
\end{equation}
Then $S$ is sub-orthocentric.
\end{lemma}
\begin{proof}
We name vertices by their indices. By \eqref{elim} all facets are nonobtuse. Fix a vertex $v$, let $F$ be its opposite facet, with weights $u_{ij}=w^v_{ij}$, and let $p$ be the projection of $v$ on $F$. Its barycentric coordinates are $p_i=w_{vi}/w_v\ge0$, so $p\in F$. Suppose that $p$ is not in the sub-orthocentric set of $F$. Then there is a vertex $\ell$ of $F$ such that $F^{(\ell)}$ has nonempty interior and $p$ lies in $\inter F^{(\ell)}$ or in the relative interior of the facet $F_\ell$ of $F$ opposite $\ell$. Take $i,j$ as in \eqref{good}.

Let $c$ be the vector of barycentric coordinates in $F$ of the projection $\pi_j$ of $j$ on its opposite facet of $F$. So $c_j=0$, and $c_a=u_{ja}/u_j$ for $a\ne j$, where $u_j>0$. If $c_\ell=0$, then $\conv(\{\pi_j\}\cup F_\ell)$ lies in a hyperplane of $F$, so $F^{(\ell)}$ has empty interior. Hence $c_\ell>0$, that is, $u_{\ell j}>0$.

\emph{Case 1: $p\in\inter F^{(\ell)}$.} Consider the affine function $\varphi(y)=c_\ell y_i-c_iy_\ell$ of the barycentric coordinates $y$ on $F$. It is $0$ at $\pi_j$, it is $c_\ell$ at the vertex $i$, and it is $0$ at the other vertices of $F_\ell$. So $\varphi\ge0$ on $F^{(\ell)}$. Since $\varphi$ is not constant, $\varphi(p)>0$ at the interior point $p$. This says $w_{vi}u_{\ell j}>w_{v\ell}u_{ij}$. By \eqref{elim},
\[w_{vi}\Bigl(w_{\ell j}+\frac{w_{v\ell}w_{vj}}{w_v}\Bigr)>w_{v\ell}\Bigl(w_{ij}+\frac{w_{vi}w_{vj}}{w_v}\Bigr).\]
The fractions cancel, and we get $w_{vi}w_{\ell j}>w_{v\ell}w_{ij}$, against \eqref{good}.

\emph{Case 2: $p$ is in the relative interior of $F_\ell$.} Then $p_\ell=0$ and $p_i>0$, so $w_{v\ell}=0$ and $w_{vi}>0$. By \eqref{elim}, $w_{\ell j}=u_{\ell j}>0$. So $w_{vi}w_{\ell j}>0=w_{v\ell}w_{ij}$, again against \eqref{good}.
\end{proof}

\section{Proof of Theorem \ref{B}}
\textbf{The weights.} Let $n\ge5$. The $n+1$ vertices are two \emph{hubs} $\alpha,\beta$ and $n-1\ge4$ other vertices, which we divide into two \emph{clusters}. Each of these other vertices has type $\alpha$ or type $\beta$, and each cluster contains at least one vertex of each type. Put
\[x=4(n+1),\qquad M=2x^2,\qquad \delta=1/M .\]
A vertex of type $\alpha$ has weight $1$ to $\alpha$ and $x$ to $\beta$. A vertex of type $\beta$ has weight $1$ to $\beta$ and $x$ to $\alpha$. Two vertices in the same cluster have weight $M$, two vertices in different clusters have weight $0$, and $w_{\alpha\beta}=-\delta$ (Figure \ref{fig}).

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1.15,v/.style={circle,draw,fill=white,inner sep=1.5pt,minimum size=17pt,font=\small}]
\coordinate (a) at (0,1.5);\coordinate (b) at (0,-1.5);
\coordinate (p) at (-3,.9);\coordinate (q) at (-3,-.9);\coordinate (r) at (3,.9);\coordinate (s) at (3,-.9);
\draw[thick] (a)--(q) (a)--(s) (b)--(p) (b)--(r);
\draw[gray] (a)--(p) (a)--(r) (b)--(q) (b)--(s);
\draw[line width=2.4pt,blue!60!black] (p)--(q) node[midway,left=2pt,black]{$M$} (r)--(s) node[midway,right=2pt,black]{$M$};
\draw[dashed,red!75!black] (a)--(b) node[midway,right,black]{$-\delta$};
\node[v] at (a){$\alpha$};\node[v] at (b){$\beta$};
\node[v] at (p){$\alpha$};\node[v] at (q){$\beta$};\node[v] at (r){$\alpha$};\node[v] at (s){$\beta$};
\end{tikzpicture}
\caption{The weights for $n=5$. The hubs are in the middle and the clusters at the sides, with each cluster vertex labelled by its type. Grey edges have weight $1$ and thin black edges weight $x$. Pairs without an edge have weight $0$.}\label{fig}
\end{figure}

These are the weights of a simplex $S$. Indeed, for every cluster vertex $a$ we have
\[(X_\alpha-X_\beta)^2\le2\bigl[(X_\alpha-X_a)^2+(X_\beta-X_a)^2\bigr],\]
and all weights between hubs and cluster vertices are at least $1$. As $\delta\leq\frac14$, the sum in \eqref{energy} is at least $\frac12\sum_a\bigl[(X_\alpha-X_a)^2+(X_\beta-X_a)^2\bigr]$, which is positive unless $X$ is constant.

Since $w_{\alpha\beta}<0$, the facets opposite $\alpha$ and $\beta$ make an obtuse angle. So $S$ is not sub-orthocentric: the projection of $\alpha$ has a negative barycentric coordinate at $\beta$, and lies outside the opposite facet.

It remains to show that each facet $F_k$ is sub-orthocentric. We do this with Lemma \ref{crit}, for the weights $w^k$ in \eqref{elim}. We have to check that $w^k_{ij}\ge0$, and to find for each pair $v\ne\ell$ of vertices of $F_k$ two others $i\neq j$ in $F_k$ with
\begin{equation}\label{goodk}
w^k_{vi}\,w^k_{\ell j}\le w^k_{v\ell}\,w^k_{ij}.
\end{equation}
The condition \eqref{goodk} is symmetric in $v$ and $\ell$, if $i$ and $j$ are exchanged as well.

\medskip\noindent\textbf{Case A: $k$ is a hub.} By symmetry let $k=\alpha$. Write $g_a=w_{\alpha a}\in\{1,x\}$ for a cluster vertex $a$, and $s=w_\alpha$. Then $s\ge1+x-\delta\ge x$. For cluster vertices $a\neq b$, the weight $w^k_{ab}$ is $g_ag_b/s$ if they are in different clusters, and $M+g_ag_b/s$ if they are in the same cluster. Moreover,
\[x\ge w^k_{\beta a}=w_{\beta a}-\frac{\delta g_a}s\ge1-\delta\ge\tfrac12 .\]
So all weights of $F_k$ are nonnegative.
\begin{itemize}
\item \emph{$v,\ell$ in the same cluster.} Let $i\neq j$ be in the other cluster. The left side of \eqref{goodk} is $g_vg_ig_\ell g_j/s^2$, and the right side is $(M+g_vg_\ell/s)(M+g_ig_j/s)$, which is larger.
\item \emph{$v,\ell$ in different clusters.} Let $i\ne\ell$ be in the cluster of $\ell$ and $j\ne v$ in the cluster of $v$. Then all four pairs in \eqref{goodk} join different clusters, and both sides are $g_vg_\ell g_ig_j/s^2$.
\item \emph{$v=\beta$, and $\ell$ in a cluster.} Let $i\neq j$ be in the other cluster. The left side is at most $x\cdot x^2/s\le x^2$. The right side is at least $\frac12M=x^2$.
\end{itemize}

\noindent\textbf{Case B: $k$ is in a cluster $C$.} Let $C'$ be the other cluster and $s=w_k$. Then
\[0<s\le1+x+(n-2)M\le nM .\]
Since $w_{ka}=0$ for $a\in C'$, weights between different clusters are still $0$ in $F_k$. The weights between $C'$ and the hubs, and those inside $C'$, do not change. All other weights except $w_{\alpha\beta}$ do not decrease. Finally $w^k_{\alpha\beta}=\frac xs-\delta$, and
\begin{equation}\label{hubs}
M\,w^k_{\alpha\beta}\ge\frac xn-1>1 .
\end{equation}
So all weights of $F_k$ are nonnegative. It is therefore enough to make the left side of \eqref{goodk} zero, except in the last case.
\begin{itemize}
\item \emph{$v,\ell$ in the same cluster.} Let $i=\alpha$, and let $j\ne k$ be in the other cluster. Then $w^k_{\ell j}=0$.
\item \emph{$v,\ell$ in different clusters.} There are at least four cluster vertices, so there is one, say $r$, other than $k,v,\ell$. If $r$ is in the cluster of $v$, let $i=\alpha$ and $j=r$. Then $w^k_{\ell j}=0$. Otherwise let $i=r$ and $j=\alpha$. Then $w^k_{vi}=0$.
\item \emph{$v$ a hub, and $\ell$ in a cluster.} Let $j\ne k$ be in the cluster that does not contain $\ell$, and let $i$ be a cluster vertex other than $k,\ell,j$. Then $w^k_{\ell j}=0$.
\item \emph{$v=\alpha$ and $\ell=\beta$.} Let $i,j\in C'$ have types $\alpha$ and $\beta$. The left side is $w_{\alpha i}w_{\beta j}=1$, and the right side is $w^k_{\alpha\beta}M>1$ by \eqref{hubs}.\qed
\end{itemize}

\section{Computer verification and use of AI}
Theorems \ref{A} and \ref{B} have been checked in Lean 4 with Mathlib, for all $k$ and $n$ in the stated ranges. The Lean proofs follow the ones above, with one cluster of two vertices in Theorem \ref{B}. They have no gaps (\texttt{sorry}) and use only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The files are at \url{https://github.com/purritolover/open-problems}, in \texttt{results/simplex-angle-conjectures/lean}. The two parts of Remark \ref{sharp} are \emph{not} checked in Lean. A script in exact arithmetic confirms them for $n\le6$, and confirms the example of Theorem \ref{B} directly from the definitions for $n=5,6,7$. The definitions are in \texttt{Defs.lean}, and the theorems are \texttt{conjecture\_3\_25} and \texttt{conjecture\_7\_5\_false} in \texttt{Main.lean}.

August Norman directed the project and chose to pursue open questions of this kind. Claude (Opus 5.6, Anthropic), an AI model, selected the conjectures, found the proofs and the counterexample, and wrote the text, the script and the Lean files. A separate session of the same model checked the first version of the arguments, found the proof of Theorem \ref{A} given here, and wrote the Lean proofs.

\end{document}